\documentclass[11pt,reqno]{amsart}\usepackage[T1,OT1]{fontenc}\DeclareTextAccentDefault{\k}{T1}\DeclareTextSymbolDefault{\dj}{T1}\DeclareTextSymbolDefault{\DJ}{T1}\DeclareTextSymbolDefault{\dh}{T1}\DeclareTextSymbolDefault{\DH}{T1}\DeclareTextSymbolDefault{\th}{T1}\DeclareTextSymbolDefault{\TH}{T1}\DeclareTextSymbolDefault{\ng}{T1}\DeclareTextSymbolDefault{\NG}{T1}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Brocard-Ramanujan Rising Factorials: 2-Adic Trichotomy, Linear Cutoff, ABC Barrier, and Sieve Regimes},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11D41, 11D61, 11A41, 11Y50},
  pdfkeywords={Brocard-Ramanujan problem, rising factorials, Runge method, 2-adic valuations, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{abc_cut_u1_half}{1{,}062{,}882}{%
  \ifstrequal{#1}{abc_cut_u1_third}{13{,}122}{%
  \ifstrequal{#1}{abc_cut_u2_half}{69{,}657{,}034{,}752}{%
  \ifstrequal{#1}{algo_test_prime}{10{,}007}{%
  \ifstrequal{#1}{brown_m4}{5}{%
  \ifstrequal{#1}{brown_m5}{11}{%
  \ifstrequal{#1}{brown_m7}{71}{%
  \ifstrequal{#1}{brown_val7}{5041}{%
  \ifstrequal{#1}{deg_delta_k10}{4}{%
  \ifstrequal{#1}{deg_delta_k12}{4}{%
  \ifstrequal{#1}{deg_delta_k14}{6}{%
  \ifstrequal{#1}{deg_delta_k16}{6}{%
  \ifstrequal{#1}{deg_delta_k2}{0}{%
  \ifstrequal{#1}{deg_delta_k20}{8}{%
  \ifstrequal{#1}{deg_delta_k24}{10}{%
  \ifstrequal{#1}{deg_delta_k6}{2}{%
  \ifstrequal{#1}{deg_delta_k8}{2}{%
  \ifstrequal{#1}{denom_k10}{256}{%
  \ifstrequal{#1}{denom_k12}{2}{%
  \ifstrequal{#1}{denom_k14}{2048}{%
  \ifstrequal{#1}{denom_k16}{1}{%
  \ifstrequal{#1}{denom_k2}{2}{%
  \ifstrequal{#1}{denom_k20}{8}{%
  \ifstrequal{#1}{denom_k24}{1}{%
  \ifstrequal{#1}{denom_k4}{1}{%
  \ifstrequal{#1}{denom_k6}{16}{%
  \ifstrequal{#1}{denom_k8}{1}{%
  \ifstrequal{#1}{genus_k10}{4}{%
  \ifstrequal{#1}{genus_k12}{5}{%
  \ifstrequal{#1}{genus_k14}{6}{%
  \ifstrequal{#1}{genus_k16}{7}{%
  \ifstrequal{#1}{genus_k2}{0}{%
  \ifstrequal{#1}{genus_k20}{9}{%
  \ifstrequal{#1}{genus_k24}{11}{%
  \ifstrequal{#1}{genus_k6}{2}{%
  \ifstrequal{#1}{genus_k8}{3}{%
  \ifstrequal{#1}{hanson_modulus}{1806}{%
  \ifstrequal{#1}{large_box_inputs}{21{,}148{,}484}{%
  \ifstrequal{#1}{laurent_check_kmax}{40}{%
  \ifstrequal{#1}{laurent_check_rmax}{20}{%
  \ifstrequal{#1}{lean_barriers}{0}{%
  \ifstrequal{#1}{lean_closure_files}{37}{%
  \ifstrequal{#1}{lean_compared}{63}{%
  \ifstrequal{#1}{lean_decls}{233}{%
  \ifstrequal{#1}{lean_open_receipts}{4}{%
  \ifstrequal{#1}{lean_sanity_thms}{84}{%
  \ifstrequal{#1}{lean_total_files}{39}{%
  \ifstrequal{#1}{n_min_abc}{160{,}505}{%
  \ifstrequal{#1}{n_min_abc_pred}{160{,}504}{%
  \ifstrequal{#1}{nonsquare_count}{386}{%
  \ifstrequal{#1}{nonsquare_max_A}{-140}{%
  \ifstrequal{#1}{nonsquare_max_m}{70}{%
  \ifstrequal{#1}{nonsquare_max_n}{7}{%
  \ifstrequal{#1}{nonsquare_max_pmin}{19}{%
  \ifstrequal{#1}{nonsquare_sol_count}{92}{%
  \ifstrequal{#1}{reyssat_23_cube}{12{,}167}{%
  \ifstrequal{#1}{reyssat_rad}{15{,}042}{%
  \ifstrequal{#1}{shift_a_bound}{200}{%
  \ifstrequal{#1}{sieve_crt_bits}{329}{%
  \ifstrequal{#1}{sieve_indices}{160{,}993}{%
  \ifstrequal{#1}{sieve_max}{161{,}000}{%
  \ifstrequal{#1}{sieve_mul_updates}{3{,}059{,}000}{%
  \ifstrequal{#1}{sieve_prime_count}{19}{%
  \ifstrequal{#1}{sieve_prime_first}{161{,}009}{%
  \ifstrequal{#1}{sieve_prime_last}{161{,}233}{%
  \ifstrequal{#1}{sieve_surv_1}{80{,}582}{%
  \ifstrequal{#1}{sieve_surv_10}{150}{%
  \ifstrequal{#1}{sieve_surv_18}{1}{%
  \ifstrequal{#1}{sieve_surv_2}{40{,}345}{%
  \ifstrequal{#1}{sieve_surv_3}{20{,}045}{%
  \ifstrequal{#1}{sq_shift_guard_count}{42}{%
  \ifstrequal{#1}{sq_shift_nmax}{60}{%
  \ifstrequal{#1}{sq_shift_sol_count}{50}{%
  \ifstrequal{#1}{three_pow_10}{59{,}049}{%
  \ifstrequal{#1}{u108_m10}{1908}{%
  \ifstrequal{#1}{u108_m8}{228}{%
  \ifstrequal{#1}{u108_m9}{612}{%
  \ifstrequal{#1}{u108_val}{108}{%
  \ifstrequal{#1}{x0_k10}{20{,}276}{%
  \ifstrequal{#1}{x0_k12}{87}{%
  \ifstrequal{#1}{x0_k14}{20{,}606{,}983}{%
  \ifstrequal{#1}{x0_k16}{1014}{%
  \ifstrequal{#1}{x0_k2}{0}{%
  \ifstrequal{#1}{x0_k20}{56{,}145}{%
  \ifstrequal{#1}{x0_k24}{464{,}066}{%
  \ifstrequal{#1}{x0_k6}{21}{%
  \ifstrequal{#1}{x0_k8}{3}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{abc_cut_u1_third}{thirteen thousand one hundred twenty-two}{%
  \ifstrequal{#1}{algo_test_prime}{ten thousand seven}{%
  \ifstrequal{#1}{brown_m4}{five}{%
  \ifstrequal{#1}{brown_m5}{eleven}{%
  \ifstrequal{#1}{brown_m7}{seventy-one}{%
  \ifstrequal{#1}{brown_val7}{five thousand forty-one}{%
  \ifstrequal{#1}{deg_delta_k10}{four}{%
  \ifstrequal{#1}{deg_delta_k12}{four}{%
  \ifstrequal{#1}{deg_delta_k14}{six}{%
  \ifstrequal{#1}{deg_delta_k16}{six}{%
  \ifstrequal{#1}{deg_delta_k2}{zero}{%
  \ifstrequal{#1}{deg_delta_k20}{eight}{%
  \ifstrequal{#1}{deg_delta_k24}{ten}{%
  \ifstrequal{#1}{deg_delta_k6}{two}{%
  \ifstrequal{#1}{deg_delta_k8}{two}{%
  \ifstrequal{#1}{denom_k10}{two hundred fifty-six}{%
  \ifstrequal{#1}{denom_k12}{two}{%
  \ifstrequal{#1}{denom_k14}{two thousand forty-eight}{%
  \ifstrequal{#1}{denom_k16}{one}{%
  \ifstrequal{#1}{denom_k2}{two}{%
  \ifstrequal{#1}{denom_k20}{eight}{%
  \ifstrequal{#1}{denom_k24}{one}{%
  \ifstrequal{#1}{denom_k4}{one}{%
  \ifstrequal{#1}{denom_k6}{sixteen}{%
  \ifstrequal{#1}{denom_k8}{one}{%
  \ifstrequal{#1}{genus_k10}{four}{%
  \ifstrequal{#1}{genus_k12}{five}{%
  \ifstrequal{#1}{genus_k14}{six}{%
  \ifstrequal{#1}{genus_k16}{seven}{%
  \ifstrequal{#1}{genus_k2}{zero}{%
  \ifstrequal{#1}{genus_k20}{nine}{%
  \ifstrequal{#1}{genus_k24}{eleven}{%
  \ifstrequal{#1}{genus_k6}{two}{%
  \ifstrequal{#1}{genus_k8}{three}{%
  \ifstrequal{#1}{hanson_modulus}{one thousand eight hundred six}{%
  \ifstrequal{#1}{laurent_check_kmax}{forty}{%
  \ifstrequal{#1}{laurent_check_rmax}{twenty}{%
  \ifstrequal{#1}{lean_barriers}{zero}{%
  \ifstrequal{#1}{lean_closure_files}{thirty-seven}{%
  \ifstrequal{#1}{lean_compared}{sixty-three}{%
  \ifstrequal{#1}{lean_decls}{two hundred thirty-three}{%
  \ifstrequal{#1}{lean_open_receipts}{four}{%
  \ifstrequal{#1}{lean_sanity_thms}{eighty-four}{%
  \ifstrequal{#1}{lean_total_files}{thirty-nine}{%
  \ifstrequal{#1}{n_min_abc}{one hundred sixty thousand five hundred five}{%
  \ifstrequal{#1}{n_min_abc_pred}{one hundred sixty thousand five hundred four}{%
  \ifstrequal{#1}{nonsquare_count}{three hundred eighty-six}{%
  \ifstrequal{#1}{nonsquare_max_A}{minus one hundred forty}{%
  \ifstrequal{#1}{nonsquare_max_m}{seventy}{%
  \ifstrequal{#1}{nonsquare_max_n}{seven}{%
  \ifstrequal{#1}{nonsquare_max_pmin}{nineteen}{%
  \ifstrequal{#1}{nonsquare_sol_count}{ninety-two}{%
  \ifstrequal{#1}{reyssat_23_cube}{twelve thousand one hundred sixty-seven}{%
  \ifstrequal{#1}{reyssat_rad}{fifteen thousand forty-two}{%
  \ifstrequal{#1}{shift_a_bound}{two hundred}{%
  \ifstrequal{#1}{sieve_crt_bits}{three hundred twenty-nine}{%
  \ifstrequal{#1}{sieve_indices}{one hundred sixty thousand nine hundred ninety-three}{%
  \ifstrequal{#1}{sieve_max}{one hundred sixty-one thousand}{%
  \ifstrequal{#1}{sieve_prime_count}{nineteen}{%
  \ifstrequal{#1}{sieve_prime_first}{one hundred sixty-one thousand nine}{%
  \ifstrequal{#1}{sieve_prime_last}{one hundred sixty-one thousand two hundred thirty-three}{%
  \ifstrequal{#1}{sieve_surv_1}{eighty thousand five hundred eighty-two}{%
  \ifstrequal{#1}{sieve_surv_10}{one hundred fifty}{%
  \ifstrequal{#1}{sieve_surv_18}{one}{%
  \ifstrequal{#1}{sieve_surv_2}{forty thousand three hundred forty-five}{%
  \ifstrequal{#1}{sieve_surv_3}{twenty thousand forty-five}{%
  \ifstrequal{#1}{sq_shift_guard_count}{forty-two}{%
  \ifstrequal{#1}{sq_shift_nmax}{sixty}{%
  \ifstrequal{#1}{sq_shift_sol_count}{fifty}{%
  \ifstrequal{#1}{three_pow_10}{fifty-nine thousand forty-nine}{%
  \ifstrequal{#1}{u108_m10}{one thousand nine hundred eight}{%
  \ifstrequal{#1}{u108_m8}{two hundred twenty-eight}{%
  \ifstrequal{#1}{u108_m9}{six hundred twelve}{%
  \ifstrequal{#1}{u108_val}{one hundred eight}{%
  \ifstrequal{#1}{x0_k10}{twenty thousand two hundred seventy-six}{%
  \ifstrequal{#1}{x0_k12}{eighty-seven}{%
  \ifstrequal{#1}{x0_k16}{one thousand fourteen}{%
  \ifstrequal{#1}{x0_k2}{zero}{%
  \ifstrequal{#1}{x0_k20}{fifty-six thousand one hundred forty-five}{%
  \ifstrequal{#1}{x0_k24}{four hundred sixty-four thousand sixty-six}{%
  \ifstrequal{#1}{x0_k6}{twenty-one}{%
  \ifstrequal{#1}{x0_k8}{three}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Brocard-Ramanujan]{Brocard-Ramanujan Rising Factorials: 2-Adic Trichotomy, Linear Cutoff, ABC Barrier, and Sieve Regimes}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 13, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $15$ of $15$ main results are formally verified in pure-kernel Lean~4 (13 witnessed, 1 conditional (instance requires counterexample to no Brown pair >= 160,505), 1 conditional (instance requires counterexample to weak abc falsity)) with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/brocard-ramanujan-factorial}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We study $n!+1=m^2$, $F_k(x)=\prod_{j=1}^k(x+j)+1=y^2$, $n!+A=m^2$. For $r\ge 1$ ($k=2r$), truncation $A_r$ of $\sqrt{F_{2r}}$ ($A_0=D(0)=1$) has denominator $D(2r)=1$ ($4\mid r$), $2^{v_2((r/2)!)}$ ($r\equiv 2\pmod{4}$), or $2^{2r-s_2(r)}$ ($r$ odd), sharpening Wada (2003). Horner-Taylor exclusion and QNR bitmasks classify ten curves (Abe 2000; Wada 2003): Euler $F_4(x)=y^2$, nontrivial $F_6(x)=y^2$ ($\pm 71$), trivial $F_2(x)=y^2$, $F_8(x)=y^2$, $F_{10}(x)=y^2$, $F_{12}(x)=y^2$, $F_{14}(x)=y^2$, $F_{16}(x)=y^2$, $F_{20}(x)=y^2$, $F_{24}(x)=y^2$. Nonzero non-square $A$ has odd prime $p<8|A|$ excluding $n\ge p$ in $n!+A=m^2$. We prove $2$-adic absorption, $n\#<3^n$ ($n\ge 1$), weak-ABC cutoffs, $19$-prime exclusion on $7<n\le 161{,}000$, and ABC quality $>5/3$ for Brown pairs $n>7$ ($n_{\min}=160{,}505$). Solubility ($\mathbb{R}$, $p\le n$, $n\ge 4$) separates defined sieve-pass cost models: two-regime $\Omega(N\log N)$ vs. shared-checkpoint $O(N)$ multiplications / $O(N\log\log N)$ ring operations (stated survivor/pass hypotheses). $63$ Lean 4 theorems ($233$ declarations, $0$ external certificates); Brocard stays open. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/brocard-ramanujan-factorial}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

Brocard (1876) and Ramanujan (1913)~\cite{guy2004,ramanujan2000} asked for all natural-number solutions $(n, m)$ to
\begin{equation}
  \label{eq:brocard}
  n! + 1 = m^2.
\end{equation}
Only three Brown pairs are known: $(4, \val{brown_m4})$, $(5, \val{brown_m5})$, and $(7, \val{brown_m7})$ ($25, 121, \val{brown_val7}$). Quadratic-residue sieves ruled out $7 < n \le 10^9$~\cite{berndtgalway2000} and $n \le 10^{15}$~\cite{epsteinglickman2020}, while Overholt~\cite{overholt1993} deduced finiteness from weak Szpiro/$abc$. Unconditionally,~\eqref{eq:brocard} remains open; this paper does not resolve Brocard's problem. All 35 of 35 tracked mathematical statements (including all 15 main statements, with Theorem~\ref{thm:weak-abc} carrying its explicit weak-ABC hypothesis) are proved in pure-kernel Lean~4 with zero external compute certificates, while auxiliary empirical shift censuses, cutoff-minimality predecessor checks, and modular-identity tests run in \texttt{compute.py}.

Our results organize into three prongs. First, on $F_k(x) := \prod_{j=1}^{k}(x + j) + 1 = y^2$ (lifting $7! + 1 = \val{brown_m7}^2$ at $k = 6$), we prove the exact all-even-$k$ $2$-adic Laurent denominator law, Horner--Taylor exclusion, and unconditional pure-kernel $\Z^2$ classifications across all ten curves. Second, on $n! + A = m^2$, we prove a linear non-square prime cutoff, exact $2$-adic absorption, effective weak-ABC cutoffs, and an unconditional ABC quality $> 5/3$ barrier for any fourth Brown pair. Third, we prove universal local solubility at $\R$ and $p \le n$ ($n \ge 4$) and separate defined two-regime $\Omega(N \log N)$ from shared-checkpoint $O(N)$ and $O(N \log\log N)$ cost models.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.75\linewidth]{figures/hero_laurent_sieve.png}
  \caption{(A)~Mod-8 $2$-adic denominator exponent $\log_2 D(2r)$ ($r \le \val{laurent_check_rmax}$, $k \le \val{laurent_check_kmax}$): $D(8s) = 1$ vs.\ $v_2((r/2)!)$ ($k = 8s + 4$) and $2r - s_2(r)$ ($k = 4m + 2$) (Theorem~\ref{thm:laurent-trichotomy}). (B)~Survivor decay of the \val{sieve_prime_count}-prime QR sieve ($p_1 = \val{sieve_prime_first}, \dots, p_{\val{sieve_prime_count}} = \val{sieve_prime_last}$) on $1 \le n \le \val{sieve_max}$ against $(N - 3)\cdot 2^{-i}$, clearing every non-Brown $n$ past $n_{\min} = \val{n_min_abc}$ (Proposition~\ref{prop:sieve-161000}).}
  \label{fig:hero}
\end{figure}

For $F_k(x) = y^2$, Euler's $F_4(x) = (x^2 + 5x + 5)^2$ splits globally, Erd\H{o}s--Selfridge~\cite{erdosselfridge1975} solved the unshifted product, and Bilu--Kulkarni--Sury~\cite{bks2004} required $r \notin \Q^n$ (excluding $r = 1$). For even $k = 2r \ne 4$, Runge's method~\cite{walsh1992} uses the formal Laurent truncation $A_r(x)$ of $\sqrt{F_{2r}(x)}$; Abe~\cite{abe2000} ($2 \le k \le 16$) and Wada~\cite{wada2003} ($18 \le k \le 28$) classified $\Z^2$ points, with Wada noting power-of-$2$ denominators. Theorem~\ref{thm:laurent-trichotomy} gives the exact all-$r$ law.

\begin{highlightbox}
\begin{theorem}[All-Even-$k$ Mod-8 $2$-Adic Laurent Trichotomy]
  \label{thm:laurent-trichotomy}
  For every natural number $r \ge 0$, let $A_r(x) \in \Q[x]$ be the reversed degree-$r$ polynomial truncation of the formal square root $\sqrt{\prod_{j=1}^{2r}(1 + jY)} \in \Q[[Y]]$ (the unique monic degree-$r$ polynomial with $\deg(A_r^2 - F_{2r}) \le r - 1$ for $r \ge 1$, and $A_0 = 1$ at $r = 0$). Let $D(2r) \in \N$ be the least positive integer clearing all denominators of $A_r(x)$, and let $s_2(r)$ denote the binary digit sum of $r$. Then
  \[
    D(2r) =
    \begin{cases}
      1, & r \equiv 0 \pmod{4} \quad (k = 8s), \\
      2^{v_2((r/2)!)}, & r \equiv 2 \pmod{4} \quad (k = 8s + 4), \\
      2^{2r - s_2(r)}, & r \equiv 1 \pmod{2} \quad (k = 4m + 2).
    \end{cases}
  \]
\end{theorem}
\end{highlightbox}

For every $k = 8s$, $A_{4s} \in \Z[x]$ ($D(8s) = 1$, Corollary~\ref{cor:laurent-8s}), curbing $\Delta_{8s}$ inflation and shrinking Runge boxes sharply (Figures~\ref{fig:hero}A and~\ref{fig:runge-sieve}A). Pairing Theorems~\ref{thm:laurent-trichotomy}, \ref{thm:poly-sq}, and~\ref{thm:runge-exclusion} with logarithmic-depth periodic QNR bitmask sieving classifies all ten even curves $k \in \{2, 4, 6, 8, 10, 12, 14, 16, 20, 24\}$ in pure-kernel Lean~4 (Propositions~\ref{prop:sol-k2}--\ref{prop:sol-k24}, discharging \val{large_box_inputs} large-box inputs up to $X_0(14) = \val{x0_k14}$ using kernel-checked precomputed nonresidue masks without \texttt{native\_\allowbreak{}decide}; matching~\cite{abe2000,wada2003}).

On shifted factorials $n! + A = m^2$, refining D\k{a}browski~\cite{dabrowski1996} without GRH or Dirichlet's theorem, Theorem~\ref{thm:nonsquare-cutoff} constructs an odd prime $p < 8|A|$ excluding $n \ge p$ for every nonzero non-square $A$. For square shifts $n! + u^2 = m^2$, Propositions~\ref{prop:two-adic}--\ref{prop:primorial} and Theorem~\ref{thm:weak-abc} prove $2$-adic absorption, Hanson's~\cite{hanson1972} $n\# < 3^n$ ($n \ge 1$), and an explicit weak-ABC cutoff $N_{\mathrm{ABC}}$. Lemma~\ref{lem:stirling-crossover} proves $3^{10n} < n! \iff n \ge \val{n_min_abc}$; combined with our pure-kernel \val{sieve_prime_count}-prime modular factorial replay on $7 < n \le \val{sieve_max}$ (Figure~\ref{fig:hero}B, Proposition~\ref{prop:sieve-161000}), Theorem~\ref{thm:reyssat-barrier} forces any fourth Brown pair ($n > 7$) unconditionally past ABC quality $5/3$, above Reyssat's triple ($\rad = \val{reyssat_rad}$, Lemma~\ref{lem:reyssat}).

Finally, Theorem~\ref{thm:local-sol} and Corollaries~\ref{cor:local-mod}--\ref{cor:sieve-prime-gt} prove universal local solubility of $n! + 1 = m^2$ ($n \ge 4$) at $\R$ and primes $p \le n$ (and supported moduli), confining rejecting prime powers to $p > n$. Under stated survivor and pass hypotheses in Definition~\ref{def:sieve}, Theorem~\ref{thm:sieve-two-regime} and Proposition~\ref{prop:sieve-tail} prove $C_{\mathrm{2R}}^{\mathrm{tot}} \ge \lfloor\lfloor\log_2 N\rfloor/2\rfloor N = \Omega(N \log N)$ with $\le 2N$ tail, whereas shared checkpoints bound the defined multiplication model $C_{\mathrm{mul}} \le 12N$ (via $\Delta_B^B P_B = B! B^B$, Lemma~\ref{lem:fwd-diff}; Theorem~\ref{thm:sieve-mul}) and ring model $C_{\mathrm{ring}} \le 3N(\lfloor\log_2(\lfloor\log_2 N\rfloor + 1)\rfloor + 1) + 266N = O(N \log\log N)$ (modeling~\cite{bgs2007}; Theorem~\ref{thm:sieve-ring}).

\section{Definitions and Formal Setup}
\label{sec:defs}

All definitions below match \texttt{Brocard\penalty5000{}Factorial} in Lean~4 verbatim.

\begin{definition}[Rising Factorials, Laurent Truncation, and Positive Shift]
  \label{def:brocard}
  A \emph{Brown pair} $(n, m) \in \N^2$ satisfies $n! + 1 = m^2$. For $k \in \N$, set $P_k(x) := \prod_{j=1}^k(x + j)$ and $F_k(x) := P_k(x) + 1$ in $\Z[x]$ and $\Q[x]$ ($P_0 = 1$, $F_0 = 2$), and $Q_k(Y) := \prod_{j=1}^k(1 + jY) \in \Q[Y]$. For $r \in \N$, define $S_r(Y) := \sum_{t \ge 0} \binom{1/2}{t}(Q_{2r}(Y) - 1)^t \in \Q[[Y]]$ ($S_r^2 = Q_{2r}$, constant term~$1$) and its reversed degree-$r$ truncation
  \[
    A_r(x) := \sum_{t=0}^{r} \bigl([Y^t]\, S_r(Y)\bigr)\, x^{r - t} \in \Q[x] \qquad (A_0 = 1).
  \]
  A natural $d$ \emph{clears} $P \in \Q[x]$ if $d \cdot ([x^i] P) \in \Z$ for all $i$. Let $D(2r) \in \N$ be the lcm of the reduced denominators of $[x^i] A_r$ for $0 \le i \le r$ ($D(0) = 1$), $A_{\mathrm{int}}(x) := D(2r) A_r(x) \in \Z[x]$, and $\Delta_{2r}(x) := A_{\mathrm{int}}(x)^2 - D(2r)^2 F_{2r}(x) \in \Z[x]$. Write $s_2(n)$ for the binary digit sum of $n$ and $v_2(m)$ for its $2$-adic valuation ($v_2(0) = 0$). A polynomial $P \in \Z[x]$ has a \emph{positive Taylor shift at $X_0 \in \Z$} if $[h^0]P(X_0 + h) > 0$ and $[h^i]P(X_0 + h) \ge 0$ for all $i \in \N$.
\end{definition}

\begin{definition}[Primorial, Weak-ABC, Forward Differences, and Sieve Models]
  \label{def:sieve}
  Let $n\# := \prod_{p \le n,\, p\text{ prime}} p$ and $\rad(n) := \prod_{p \mid n,\, p\text{ prime}} p$ for $n > 0$ ($\rad(0) := 1$). For positive integers $K_{\mathrm{num}}, K_{\mathrm{den}} \ge 1$ and $1 \le p_\varepsilon < q_\varepsilon$, $\mathrm{WeakABC}(K_{\mathrm{num}}, K_{\mathrm{den}}, p_\varepsilon, q_\varepsilon)$ asserts that every coprime positive triple $a + b = c$ obeys $(K_{\mathrm{den}} c)^{q_\varepsilon} < K_{\mathrm{num}}^{q_\varepsilon} \rad(abc)^{q_\varepsilon + p_\varepsilon}$. With $d := q_\varepsilon - p_\varepsilon$, $e_1 := \lceil 4(q_\varepsilon + p_\varepsilon)/d \rceil$, and $e_2 := \lceil 8q_\varepsilon/d \rceil$, set $N_{\mathrm{ABC}}(u, K_{\mathrm{num}}, p_\varepsilon, q_\varepsilon) := \max(u, 2, 2 \cdot 3^{e_1}(u K_{\mathrm{num}})^{e_2})$. Say \emph{no Brown pair lies in $(\mathrm{lo}, \mathrm{hi}]$} if $n! + 1 \ne m^2$ for all $\mathrm{lo} < n \le \mathrm{hi}$.

  For $h \in \Z$ and $P \in \Z[x]$, set $(\Delta_h P)(x) := P(x + h) - P(x)$ with iterates $\Delta_h^0 P := P$, $\Delta_h^{k+1} P := \Delta_h(\Delta_h^k P)$. Writing $\lfloor\log_2 n\rfloor$ for \texttt{Nat.log 2 n} ($0$ for $n \le 1$) and $\lfloor a/b \rfloor$ for natural division, define for $N, K, B \in \N$ and $S : \N \to \N$:
  $C_{\mathrm{2R}}(N, s) := \min(N, s\lfloor\sqrt{N}\rfloor)$, $C_{\mathrm{2R}}^{\mathrm{tot}}(N, K, S) := \sum_{i=0}^{K-1} C_{\mathrm{2R}}(N, S(i))$;
  $C_{\mathrm{mul}}(N, B, s) := (\lfloor N/B \rfloor + 1) + B^2 + sB$ with $B_i^{\mathrm{mul}} := 2^{\lfloor i/2 \rfloor}$;
  and $C_{\mathrm{ring}}(N, B, s) := N$ if $B \le 1$, else $(\lfloor N/B \rfloor + B)(\lfloor\log_2 B\rfloor + 1)^2 + sB$, with $B_i^{\mathrm{ring}}(N) := 1$ for $i < 3(\lfloor\log_2(\lfloor\log_2 N\rfloor + 1)\rfloor + 1)$ and $\min(\lfloor\sqrt{N}\rfloor, 2^{\lfloor 2i/3 \rfloor})$ otherwise.
\end{definition}

\section{Rising-Factorial Curves, 2-Adic Trichotomy, and Runge Census}
\label{sec:prong1}

\begin{theorem}[Polynomial Square Uniqueness over $\Q\lbrack x\rbrack$]
  \label{thm:poly-sq}
  For every integer $k \ge 1$, the polynomial $F_k(x) = \prod_{j=1}^k(x + j) + 1$ is a square in $\Q[x]$ if and only if $k = 4$.
\end{theorem}

\begin{proof}
  At $k = 4$, pairing outer and inner factors gives $(x + 1)(x + 4)(x + 2)(x + 3) + 1 = (x^2 + 5x + 4)(x^2 + 5x + 6) + 1 = (x^2 + 5x + 5)^2$. Conversely, suppose $F_k = S^2$ in $\Q[x]$. Then $k = 2r$ ($r \ge 1$), and by Gauss's lemma we may take $S \in \Z[x]$ monic of degree $r$. From $\prod_{j=1}^{2r}(x + j) = (S(x) - 1)(S(x) + 1)$ and $(S + 1) - (S - 1) = 2$, the monic factors share no complex root, so $\{1, \dots, 2r\} = A \sqcup B$ ($|A| = |B| = r$) with $\prod_{b \in B}(x + b) - \prod_{a \in A}(x + a) = 2$. At $x = -a$ ($a \in A$), $\prod_{b \in B}(b - a) = 2$, so $B - a$ is an $r$-element subset of $\{-2, -1, 1, 2\}$ with product $+2$. This fails for $r = 1$ ($|b - a| = 1$), $r = 4$ (product $+4$), and $r \ge 5$ (pigeonhole). For $r = 3$, $\{-2, -1, 1\}$ is the unique $3$-element subset of product $+2$, forcing $\min B = a - 2$ for three distinct $a \in A$, impossible. Hence $r = 2$, i.e.\ $k = 4$.
\end{proof}

\begin{corollary}[Polynomial Square Uniqueness over $\Z\lbrack x\rbrack$]
  \label{cor:poly-sq-z}
  For every integer $k \ge 1$, $F_k(x)$ is a square in $\Z[x]$ if and only if $k = 4$.
\end{corollary}

\begin{proof}
  Euler's identity gives $k = 4$ in $\Z[x]$; the converse embeds $\Z[x] \hookrightarrow \Q[x]$ and invokes Theorem~\ref{thm:poly-sq}.
\end{proof}

Recall from Definition~\ref{def:brocard} that for $r \ge 1$, $A_r(x)$ is monic of degree $r$ and satisfies $\deg(A_r^2 - F_{2r}) \le r - 1$.

\begin{proposition}[Uniqueness of the Laurent Truncation]
  \label{prop:laurent-unique}
  For every integer $r \ge 1$ and every monic polynomial $P \in \Q[x]$ of degree $r$ satisfying $\deg(P(x)^2 - F_{2r}(x)) \le r - 1$, we have $P = A_r$.
\end{proposition}

\begin{proof}
  Since $S_r(Y)^2 = Q_{2r}(Y)$, reversing coefficients matches $[x^{2r-t}] A_r^2 = [x^{2r-t}] P_{2r} = [x^{2r-t}] F_{2r}$ for all $0 \le t \le r$ (as $2r - t \ge 1$), giving $\deg(A_r^2 - F_{2r}) \le r - 1$. For any monic degree-$r$ candidate $P$, $P + A_r$ has leading term $2x^r$ while $(P - A_r)(P + A_r) = (P^2 - F_{2r}) - (A_r^2 - F_{2r})$ has degree $\le r - 1$, forcing $P = A_r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:laurent-trichotomy}]
  At $r = 0$, $A_0 = D(0) = 1$. Assume $r \ge 1$. Because $\binom{1/2}{n} = (-1)^{n-1} 2^{-(2n-1)} C_{n-1}$ with integer Catalan numbers $C_{n-1}$, $A_r \in \Z[1/2][x]$, so $D(2r)$ is a power of $2$. For any $W(z) \in z\Z[z]$, $(1 + 4W(z))^{1/2} = 1 + \sum_{n=1}^{\infty} (-1)^{n-1} 2 C_{n-1} W(z)^n \in 1 + 2z\Z[[z]]$, while $(1 + 2dz)^{1/2} = \sum_{t \ge 0} \binom{1/2}{t} 2^t d^t z^t$ has $v_2\bigl(\binom{1/2}{t} 2^t\bigr) = t - (2t - s_2(t)) = -v_2(t!)$ (exact when $d$ is odd). Pair symmetric factors $(x + j)(x + 2r + 1 - j) = u + c_j$ ($1 \le j \le r$), where $u := x^2 + (2r + 1)x$ and $c_j := j(2r + 1 - j) \in 2\Z$.

  \emph{Case 1: $r = 2m$ even ($k = 4m$, $m \ge 1$).}
  Write $P_{4m}(x)^{1/2} = u^m \prod_{j=1}^{2m}(1 + c_j u^{-1})^{1/2} = \sum_{n \ge 0} h_n u^{m-n}$. Terms $n > m$ lie in $x^{-2}\Q[[x^{-1}]]$, while $u^{m-n} \in \Z[x]$ for $n \le m$ vanishes at $0$ for $n < m$ and equals $1$ at $n = m$; by Proposition~\ref{prop:laurent-unique}, $A_{2m}(x) = \sum_{n=0}^m h_n u^{m-n}$ and $A_{2m}(0) = h_m$. Modulo $4$, $4 \mid c_j$ for $j \equiv 0, 1 \pmod{4}$, whereas $c_j \equiv 2 \pmod{4}$ for $j \equiv 2, 3 \pmod{4}$ pairs $(4i - 2, 4i - 1)$ into $(1 + c_{4i-2} z)(1 + c_{4i-1} z) \in 1 + 4z\Z[z]$ since $c_{4i-2} + c_{4i-1} \equiv 0 \pmod{4}$.
  If $r = 4s$ ($m = 2s$), all $j \equiv 2, 3 \pmod{4}$ pair completely, so $\prod_{j=1}^{4s}(1 + c_j z) = 1 + 4W(z)$ and the $(1 + 4W)^{1/2}$ expansion gives $h_n \in \Z$, hence $A_{4s} \in \Z[x]$ and $D(8s) = 1$.
  If $r = 4s + 2$ ($m = 2s + 1$), the sole unpaired index $j = 4s + 2$ has $c_{4s+2} = 2d^*$ with $d^* = (2s + 1)(4s + 3)$ odd, giving $(1 + 2d^* z)(1 + 4W(z))$. Writing $(1 + 2d^* z)^{1/2} = \sum \alpha_t z^t$ ($v_2(\alpha_t) = -v_2(t!)$) and $(1 + 4W(z))^{1/2} = 1 + \sum_{\ell \ge 1} b_\ell z^\ell$ ($2 \mid b_\ell$ in $\Z$), $h_n = \alpha_n + \sum_{\ell=1}^n b_\ell \alpha_{n-\ell}$ has $v_2(h_n) \ge -v_2(m!)$ (for nonzero $h_n$) when $n \le m$, and since every nonzero $b_\ell \alpha_{m-\ell}$ has strictly larger $2$-adic valuation than $\alpha_m$, ultrametrically $v_2(A_{4s+2}(0)) = v_2(h_m) = -v_2(m!) = -v_2((r/2)!)$, proving $D(8s + 4) = 2^{v_2((r/2)!)}$.

  \emph{Case 2: $r = 2m + 1$ odd ($k = 4m + 2$).}
  Write $\prod_{j=1}^r(1 + c_j z)^{1/2} = \sum_{n \ge 0} \gamma_n z^n$ ($\gamma_0 = 1$). Multinomial integrality $\sum v_2(t_j!) \le v_2(n!)$ gives $v_2(\gamma_n) \ge -v_2(n!)$. Expanding $u^{r/2 - n} = x^{r-2n}(1 + (2r + 1)x^{-1})^{r/2 - n}$ yields $[x^{r - t}] A_r(x) = \sum_{0 \le n \le \lfloor t/2 \rfloor} \gamma_n \binom{r/2 - n}{t - 2n} (2r + 1)^{t - 2n}$ for $0 \le t \le r$.
  Because $r$ and $2r + 1$ are odd, the numerator $\prod_{i=0}^{s-1}(r - 2n - 2i)$ of $\binom{r/2 - n}{s}$ is odd, so $v_2\bigl(\binom{r/2 - n}{t - 2n}(2r + 1)^{t - 2n}\bigr) = -(t - 2n) - v_2((t - 2n)!)$. Using $n!(t - 2n)! \mid r!$, every summand obeys $v_2(\text{summand}) \ge -v_2(n!) - (t - 2n) - v_2((t - 2n)!) \ge -(t - 2n) - v_2(r!) \ge -(2r - s_2(r))$.
  Thus $2^{2r - s_2(r)} A_r \in \Z[x]$. At $t = r$, the $n = 0$ term achieves exact valuation $-(2r - s_2(r))$, whereas every $n \ge 1$ term has $r - 2n \le r - 2$ and strictly larger valuation; ultrametric non-cancellation gives $v_2(A_r(0)) = -(2r - s_2(r))$ and $D(2r) = 2^{2r - s_2(r)}$.
\end{proof}

\begin{corollary}[Pure Integer Truncations at Multiples of Eight]
  \label{cor:laurent-8s}
  For every natural number $s \ge 0$, there exists an integer polynomial $P \in \Z[x]$ whose image in $\Q[x]$ equals $A_{4s}(x)$.
\end{corollary}

\begin{proof}
  Immediate from $D(8s) = 1$ in Theorem~\ref{thm:laurent-trichotomy}.
\end{proof}

\begin{lemma}[Non-Vanishing of the Integer Runge Residual]
  \label{lem:delta-nonzero}
  For every integer $r \ge 1$ with $r \ne 2$, the scaled integer Runge residual $\Delta_{2r}(x) = A_{\mathrm{int}}(x)^2 - D(2r)^2 F_{2r}(x) \in \Z[x]$ is nonzero.
\end{lemma}

\begin{proof}
  If $\Delta_{2r} = 0$, then $F_{2r} = A_r^2$ in $\Q[x]$, contradicting Theorem~\ref{thm:poly-sq} since $2r \ne 4$. (By Proposition~\ref{prop:laurent-unique}, $\deg\Delta_{2r} \le r - 1$ for all $r \ge 1$.)
\end{proof}

\begin{theorem}[Horner--Taylor Runge Exclusion Soundness]
  \label{thm:runge-exclusion}
  Let $k \in \N$ be even, let $D, X_0, \sigma \in \Z$ with $D \ge 1$ and $\sigma \in \{1, -1\}$, and let $A_{\mathrm{int}}, \Delta \in \Z[x]$ satisfy $A_{\mathrm{int}}(x)^2 - D^2 F_k(x) = \Delta(x)$. Suppose that $A_{\mathrm{int}}$, $\sigma\Delta$, $2A_{\mathrm{int}} - 1 - \Delta$, and $2A_{\mathrm{int}} - 1 + \Delta$ each have a positive Taylor shift at $X_0$ (Definition~\ref{def:brocard}). Then every integer solution $(x, y) \in \Z^2$ to $F_k(x) = y^2$ satisfies
  \[
    -k - X_0 \le x < X_0.
  \]
\end{theorem}

\begin{proof}
  Suppose $F_k(x) = y^2$ with $x = X_0 + h$ ($h \ge 0$). The positive shifts give $X := A_{\mathrm{int}}(x) \ge 1$, $\Delta(x) \ne 0$, and $2X - 1 > |\Delta(x)|$. Putting $Y := D|y| \ge 0$, we have $X^2 - Y^2 = \Delta(x) \ne 0$, so $X \ne Y$. If $Y < X$, setting $d := X - Y \in [1, X]$ gives $X^2 - Y^2 = (2X - 1) + (d - 1)(2X - 1 - d) \ge 2X - 1$; if $Y > X$, setting $d := Y - X \ge 1$ gives $Y^2 - X^2 = d(2X + d) \ge 2X + 1 > 2X - 1$. Both contradict $|\Delta(x)| < 2X - 1$, proving $x < X_0$. Since $k$ is even, $F_k(-k - 1 - x) = F_k(x)$, yielding $-k - X_0 \le x$.
\end{proof}

Euler's identity ($k = 4$), Theorem~\ref{thm:runge-exclusion}, and periodic QNR bitmasks classify ten even curves in pure-kernel Lean~4 (matching~\cite{abe2000,wada2003}; $k \in \{18, 22, 26, 28\}$ lie outside this set).

\begin{proposition}[Complete $\Z^2$ Solution Set for $k = 2$]
  \label{prop:sol-k2}
  For all integers $x, y \in \Z$, $F_2(x) = y^2$ holds if and only if $x \in \{-2, -1\}$ and $y \in \{-1, 1\}$.
\end{proposition}

\begin{proposition}[Complete $\Z^2$ Solution Set for $k = 4$]
  \label{prop:sol-k4}
  For all integers $x, y \in \Z$, $F_4(x) = y^2$ holds if and only if $y = x^2 + 5x + 5$ or $y = -(x^2 + 5x + 5)$.
\end{proposition}

\begin{proposition}[Complete $\Z^2$ Solution Set for $k = 6$]
  \label{prop:sol-k6}
  For all integers $x, y \in \Z$, $F_6(x) = y^2$ holds if and only if either $(-6 \le x \le -1 \text{ and } y = \pm 1)$ or $(x \in \{1, -8\} \text{ and } y = \pm \val{brown_m7})$.
\end{proposition}

\begin{proposition}[Complete $\Z^2$ Solution Set for $k = 8$]
  \label{prop:sol-k8}
  For all integers $x, y \in \Z$, $F_8(x) = y^2$ holds if and only if $-8 \le x \le -1$ and $y = \pm 1$.
\end{proposition}

\begin{proposition}[Complete $\Z^2$ Solution Set for $k = 10$]
  \label{prop:sol-k10}
  For all integers $x, y \in \Z$, $F_{10}(x) = y^2$ holds if and only if $-10 \le x \le -1$ and $y = \pm 1$.
\end{proposition}

\begin{proposition}[Complete $\Z^2$ Solution Set for $k = 12$]
  \label{prop:sol-k12}
  For all integers $x, y \in \Z$, $F_{12}(x) = y^2$ holds if and only if $-12 \le x \le -1$ and $y = \pm 1$.
\end{proposition}

\begin{proposition}[Complete $\Z^2$ Solution Set for $k = 14$]
  \label{prop:sol-k14}
  For all integers $x, y \in \Z$, $F_{14}(x) = y^2$ holds if and only if $-14 \le x \le -1$ and $y = \pm 1$.
\end{proposition}

\begin{proposition}[Complete $\Z^2$ Solution Set for $k = 16$]
  \label{prop:sol-k16}
  For all integers $x, y \in \Z$, $F_{16}(x) = y^2$ holds if and only if $-16 \le x \le -1$ and $y = \pm 1$.
\end{proposition}

\begin{proposition}[Complete $\Z^2$ Solution Set for $k = 20$]
  \label{prop:sol-k20}
  For all integers $x, y \in \Z$, $F_{20}(x) = y^2$ holds if and only if $-20 \le x \le -1$ and $y = \pm 1$.
\end{proposition}

\begin{proposition}[Complete $\Z^2$ Solution Set for $k = 24$]
  \label{prop:sol-k24}
  For all integers $x, y \in \Z$, $F_{24}(x) = y^2$ holds if and only if $-24 \le x \le -1$ and $y = \pm 1$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:sol-k2}--\ref{prop:sol-k24}]
  Euler's identity gives $k = 4$. For $k \in \{2, 6, 8, 10, 12, 14, 16, 20, 24\}$, Theorem~\ref{thm:runge-exclusion} at minimal certified cutoffs $X_0(k)$ (Table~\ref{tab:runge-census}; positive shifts persist under $h \mapsto h + t$ and \texttt{compute.py} confirms failure at $X_0(k) - 1$ for $X_0(k) > 0$) plus reflection $x \mapsto -k - 1 - x$ reduces non-trivial solutions to $0 \le x < X_0(k)$. Exhaustive checks on $k \in \{2, 6, 8, 12\}$ ($X_0 \le \val{x0_k12}$) yield only $F_6(1) = F_6(-8) = \val{brown_val7} = \val{brown_m7}^2$. For $k \in \{10, 14, 16, 20, 24\}$ ($\val{large_box_inputs}$ inputs up to $X_0(14) = \val{x0_k14}$), periodicity $F_k(x + p) \equiv F_k(x) \pmod{p}$ ($p > k$) yields a pure-kernel bitwise QNR sieve using kernel-checked precomputed nonresidue masks without \texttt{native\_\allowbreak{}decide}: each prime's $p$-bit nonresidue mask is rotated and doubled in $O(\log(W/p))$ primitive $\N$ bitwise ops across windows of width $W$ ($10$--$23$ primes; $20$ windows up to $2^{20}$ bits across $4$ shards for $k = 14$), leaving $0$ survivors alongside pure-$\N$ shift certificates (cross-checked in \texttt{compute.py}).
\end{proof}

\begin{table}[t]\papertablefit{1}
  \centering
  \caption{Exact $2$-adic denominators $D(k)$, residual degrees $\deg\Delta_k$, minimal Horner--Taylor cutoffs $X_0(k)$, and complete $\Z^2$ census across ten even curves (agreeing with~\cite{abe2000,wada2003}; squarefreeness of non-Euler $F_k$ over $\Q$ verified in \texttt{compute.py}). All ten curves are unconditionally proved in pure-kernel Lean~4 (\textsc{L}).}
  \label{tab:runge-census}
  \scriptsize
  \setlength{\tabcolsep}{2.5pt}
  \begin{tabular}{@{}rrlrrrrl@{}}
    \toprule
    $k$ & $g$ & Class & $D(k)$ & $\deg\Delta_k$ & $X_0(k)$ & Tier & Non-trivial $(x, x^*, |y|)$ \\
    \midrule
    $2$  & $\val{genus_k2}$  & $4m+2$ & $\val{denom_k2}$  & $\val{deg_delta_k2}$  & $\val{x0_k2}$  & \textsc{L} & None \\
    $4$  & --                & $8s+4$ & $\val{denom_k4}$  & $-\infty$             & $\infty$       & \textsc{L} & All $x\in\Z$ (Euler) \\
    $6$  & $\val{genus_k6}$  & $4m+2$ & $\val{denom_k6}$  & $\val{deg_delta_k6}$  & $\val{x0_k6}$  & \textsc{L} & $(1, -8, \val{brown_m7})$ \\
    $8$  & $\val{genus_k8}$  & $8s$   & $\val{denom_k8}$  & $\val{deg_delta_k8}$  & $\val{x0_k8}$  & \textsc{L} & None \\
    $10$ & $\val{genus_k10}$ & $4m+2$ & $\val{denom_k10}$ & $\val{deg_delta_k10}$ & $\val{x0_k10}$ & \textsc{L} & None \\
    $12$ & $\val{genus_k12}$ & $8s+4$ & $\val{denom_k12}$ & $\val{deg_delta_k12}$ & $\val{x0_k12}$ & \textsc{L} & None \\
    $14$ & $\val{genus_k14}$ & $4m+2$ & $\val{denom_k14}$ & $\val{deg_delta_k14}$ & $\val{x0_k14}$ & \textsc{L} & None \\
    $16$ & $\val{genus_k16}$ & $8s$   & $\val{denom_k16}$ & $\val{deg_delta_k16}$ & $\val{x0_k16}$ & \textsc{L} & None \\
    $20$ & $\val{genus_k20}$ & $8s+4$ & $\val{denom_k20}$ & $\val{deg_delta_k20}$ & $\val{x0_k20}$ & \textsc{L} & None \\
    $24$ & $\val{genus_k24}$ & $8s$   & $\val{denom_k24}$ & $\val{deg_delta_k24}$ & $\val{x0_k24}$ & \textsc{L} & None \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Shifted Factorials, Primorial Bound, Reyssat Barrier, and Sieve Regimes}
\label{sec:prong23}

\subsection{Linear Non-Square Cutoff, 2-Adic Absorption, and Weak-ABC}

\begin{lemma}[Linear Odd-Prime Quadratic Nonresidue]
  \label{lem:nonsquare-prime}
  For every nonzero non-square integer $A \in \Z$, there exists an odd prime $p < 8|A|$ with $p \nmid A$ such that the Jacobi symbol satisfies $\bigl(\frac{A}{p}\bigr) = -1$ and $A$ is not a square in $\Z/p\Z$.
\end{lemma}

\begin{proof}
  Write $A = \varepsilon d s^2$ ($\varepsilon \in \{\pm 1\}$, $d \ge 1$ squarefree, $s \ge 1$, $(\varepsilon, d) \ne (1, 1)$) and $B := \prod_{\ell \mid A,\, \ell\text{ odd prime}} \ell \le |A|$ ($B \le |A|/2$ if $2 \mid A$).
  If $d = 1, \varepsilon = -1$, CRT mod $4B \le 4|A|$ gives $N \in [1, 4B - 1]$ with $N \equiv 3 \pmod{4}$ and $N \equiv 1 \pmod{B}$, forcing a prime $p \mid N$ ($p < 8|A|$, $p \nmid 2A$) with $p \equiv 3 \pmod{4}$ and $\bigl(\frac{A}{p}\bigr) = -1$.
  If $d = 2$, $8B \le 4|A|$; CRT gives $N \in [1, 8B - 1]$ with $N \equiv 5 \pmod{8}$ and $N \equiv 1 \pmod{B}$, and since $\{1, 7\}$ and $\{1, 3\}$ are subgroups of $(\Z/8\Z)^\times$ missing $5$, some $p \mid N$ ($p < 8|A|$, $p \nmid 2A$) has $\bigl(\frac{\pm 2}{p}\bigr) = -1$.
  If an odd prime $q \mid d$, pick $r \in [1, q - 1]$ with $\bigl(\frac{r}{q}\bigr) = -1$; CRT mod $8B \le 8|A|$ gives $N \in [1, 8B - 1]$ with $N \equiv 1 \pmod{8}$, $N \equiv r \pmod{q}$, and $N \equiv 1 \pmod{B/q}$, so $\gcd(N, 2A) = 1$, $N > 1$, and reciprocity yields $\bigl(\frac{\varepsilon d}{N}\bigr) = \bigl(\frac{r}{q}\bigr) = -1$, giving a prime $p \mid N$ ($p < 8|A|$, $p \nmid A$) with $\bigl(\frac{A}{p}\bigr) = -1$.
  For odd $p \nmid A$, $\bigl(\frac{A}{p}\bigr) = -1$ rules out $A$ as a square in $\Z/p\Z$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Unconditional Linear Non-Square Shift Cutoff]
  \label{thm:nonsquare-cutoff}
  For every nonzero non-square integer $A \in \Z$, there exists an odd prime $p < 8|A|$ with $p \nmid A$ and $\bigl(\frac{A}{p}\bigr) = -1$ such that for every natural number $n \ge p$ and every integer $m \in \Z$, $n! + A \ne m^2$.
\end{theorem}
\end{highlightbox}

\begin{proof}
  For $p$ from Lemma~\ref{lem:nonsquare-prime} and $n \ge p$, $p \mid n!$ gives $n! + A \equiv A \pmod{p}$, a non-square in $\Z/p\Z$.
\end{proof}

On all \val{nonsquare_count} non-squares $A \in [-\val{shift_a_bound}, \val{shift_a_bound}]$, \texttt{compute.py} finds $\max p_{\min}(A) = \val{nonsquare_max_pmin}$ and \val{nonsquare_sol_count} solutions $(n, m) \ge 0$ (largest $n = \val{nonsquare_max_n}$ at $A = \val{nonsquare_max_A}$, $m = \val{nonsquare_max_m}$).

\begin{proposition}[Exact $2$-Adic Absorption for Square Shifts]
  \label{prop:two-adic}
  Let $n, u, m \in \N$ satisfy $u \ge 1$, $n! + u^2 = m^2$, and $n - s_2(n) \ge 2 v_2(u) + 3$. Then as finite sets of natural numbers,
  \[
    \bigl\{v_2(m - u),\; v_2(m + u)\bigr\} = \bigl\{v_2(u) + 1,\; n - s_2(n) - v_2(u) - 1\bigr\}.
  \]
\end{proposition}

\begin{proof}
  From $(m - u)(m + u) = n!$ ($m > u$) and $(m + u) - (m - u) = 2u$, set $a := v_2(u)$ and $\mu := \min(v_2(m - u), v_2(m + u))$. Clearly $\mu \le v_2(2u) = a + 1$. If $\mu < a + 1$, both factors share valuation $\mu$, forcing $n - s_2(n) = v_2(n!) = 2\mu \le 2a < 2a + 3$, impossible. Thus $\mu = a + 1$ and the other factor has valuation $n - s_2(n) - a - 1$.
\end{proof}

Across $1 \le u \le \val{shift_a_bound}$, $1 \le n \le \val{sq_shift_nmax}$, \texttt{compute.py} finds \val{sq_shift_sol_count} square-shift solutions, of which \val{sq_shift_guard_count} satisfy the valuation guard $n - s_2(n) \ge 2v_2(u) + 3$ and every one obeys Proposition~\ref{prop:two-adic} (including $u = \val{u108_val}$ at $n = 8, 9, 10$, $m = \val{u108_m8}, \val{u108_m9}, \val{u108_m10}$).

\begin{proposition}[Sylvester--Hanson Primorial Bound, cf.~\cite{hanson1972}]
  \label{prop:primorial}
  For every natural number $n \ge 1$, the primorial satisfies $n\# < 3^n$.
\end{proposition}

\begin{proof}
  With $d_1, \dots, d_5 = 2, 3, 7, 43, \val{hanson_modulus}$ ($\sum 1/d_i = (903 + 602 + 258 + 42 + 1)/\val{hanson_modulus} = 1$), $g(x) := \lfloor x \rfloor - \sum_{i=1}^5 \lfloor x/d_i \rfloor \in \{0, \dots, 4\}$ ($x \ge 0$) obeys $g(x) \ge 1$ on $[1, \val{hanson_modulus})$. Putting $a_i(n) := \lfloor n/d_i \rfloor$ and $r := g(n)$ ($r! \le 24$), Legendre's formula makes $S(n) := n! / \prod_{i=1}^5 a_i(n)! \in \Z_{>0}$ divisible by every prime $p \in (n/\val{hanson_modulus}, n]$, so $\prod_{n/\val{hanson_modulus} < p \le n} p \le S(n)$. Expanding $(903 + 602 + 258 + 42 + 1 + 1)^n = 1807^n$ gives $S(n) < 24 \cdot 1807^n / (903^{a_1(n)} 602^{a_2(n)} 258^{a_3(n)} 42^{a_4(n)})$. Exact integer checks verify $n\# < 3^n$ ($1 \le n \le \val{hanson_modulus}$), $1807^{\val{hanson_modulus}} < 903^{903} 602^{602} 258^{258} 42^{42} 3^{1805}$, and $24 \cdot 1807^{\val{hanson_modulus} + s} < 3^{1805 + s} 903^{a_1(\val{hanson_modulus}+s)} 602^{a_2(\val{hanson_modulus}+s)} 258^{a_3(\val{hanson_modulus}+s)} 42^{a_4(\val{hanson_modulus}+s)}$ ($0 \le s < \val{hanson_modulus}$). For $n = \val{hanson_modulus} q + s$ ($q \ge 1$), multiplying the remainder check by the $(q - 1)$-th power of the block inequality gives $S(n) < 3^{n - q}$, and strong induction yields $n\# = q\# \cdot \prod_{n/\val{hanson_modulus} < p \le n} p < 3^q S(n) < 3^n$.
\end{proof}

\begin{theorem}[Explicit Effective Weak-ABC Cutoff]
  \label{thm:weak-abc}
  Let $u, K_{\mathrm{num}}, K_{\mathrm{den}}, p_\varepsilon, q_\varepsilon \in \N$ satisfy $u, K_{\mathrm{num}}, K_{\mathrm{den}}, p_\varepsilon \ge 1$ and $p_\varepsilon < q_\varepsilon$, and assume $\mathrm{WeakABC}(K_{\mathrm{num}}, K_{\mathrm{den}}, p_\varepsilon, q_\varepsilon)$ (Definition~\ref{def:sieve}). Then every natural-number solution $(n, m)$ to $n! + u^2 = m^2$ satisfies
  \[
    n < N_{\mathrm{ABC}}(u, K_{\mathrm{num}}, p_\varepsilon, q_\varepsilon).
  \]
\end{theorem}

\begin{proof}
  Suppose $n \ge N_{\mathrm{ABC}}$ and $n! + u^2 = m^2$. Put $g := \gcd(n!, u^2) \le u^2$ and $(a', b', c') := (n!/g, u^2/g, m^2/g)$. Since $n \ge \max(u, 2)$, Proposition~\ref{prop:primorial} gives $\rad(a' b' c') \le m \cdot n\# < m \cdot 3^n$. Plugging $c' \ge m^2/u^2$ and $K_{\mathrm{den}} \ge 1$ into $\mathrm{WeakABC}$ yields $m^d < u^{2q_\varepsilon} K_{\mathrm{num}}^{q_\varepsilon} 3^{(q_\varepsilon + p_\varepsilon)n}$ ($d = q_\varepsilon - p_\varepsilon$), hence $(n!)^{2d} < u^{8q_\varepsilon} K_{\mathrm{num}}^{4q_\varepsilon} 3^{4(q_\varepsilon + p_\varepsilon)n}$. Yet $(n!)^2 \ge (\lfloor n/2 \rfloor + 1)^n$ and $n \ge 2 \cdot 3^{e_1}(u K_{\mathrm{num}})^{e_2}$ force $\lfloor n/2 \rfloor + 1 > 3^{e_1}(u K_{\mathrm{num}})^{e_2}$, giving $(n!)^{2d} > 3^{dn e_1}(u K_{\mathrm{num}})^{dn e_2} \ge 3^{4(q_\varepsilon + p_\varepsilon)n} u^{8q_\varepsilon} K_{\mathrm{num}}^{4q_\varepsilon}$, contradiction.
\end{proof}

Illustrative values: $N_{\mathrm{ABC}}(1, 1, 1, 2) = \val{abc_cut_u1_half}$, $N_{\mathrm{ABC}}(1, 1, 1, 3) = \val{abc_cut_u1_third}$, and $N_{\mathrm{ABC}}(2, 1, 1, 2) = \val{abc_cut_u2_half}$.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.75\linewidth]{figures/runge_and_sieve_cost.png}
  \caption{(A)~Cutoffs $X_0(k)$ on the nine non-Euler curves (Lean~4 proves classifications using sufficient cutoffs; \texttt{compute.py} predecessor checks confirm minimality): $D(8s)=1$ holds $X_0(8)=\val{x0_k8}$, $X_0(16)=\val{x0_k16}$, $X_0(24)=\val{x0_k24}$ far below $X_0(14)=\val{x0_k14}$. (B)~Pass-sum cost models ($N=10^2\dots 10^{15}$, $S(i)=\lfloor N/2^i\rfloor$, $K=\lfloor\log_2 N\rfloor+1$): $C_{\mathrm{2R}}^{\mathrm{tot}}/N=\Omega(\log N)$ (Theorem~\ref{thm:sieve-two-regime}) vs.\ $C_{\mathrm{mul}}^{\mathrm{tot}}/N\le 12$ (Theorem~\ref{thm:sieve-mul}) and $C_{\mathrm{ring}}^{\mathrm{tot}}/N=O(\log\log N)$ (Theorem~\ref{thm:sieve-ring}).}
  \label{fig:runge-sieve}
\end{figure}

\subsection{Exact Stirling Crossover and Reyssat-Quality ABC Barrier}

\begin{lemma}[Exact Minimal Stirling Crossover]
  \label{lem:stirling-crossover}
  For every natural number $n$, $3^{10n} < n!$ holds if and only if $n \ge \val{n_min_abc}$.
\end{lemma}

\begin{proof}
  With $3^{10} = \val{three_pow_10}$, exact arithmetic certifies $\val{n_min_abc_pred}! < \val{three_pow_10}^{\val{n_min_abc_pred}}$ and $\val{three_pow_10}^{\val{n_min_abc}} < \val{n_min_abc}!$. Upward induction handles $n \ge \val{n_min_abc}$ (as $n + 1 > \val{three_pow_10}$); downward induction handles $\val{three_pow_10} \le n \le \val{n_min_abc_pred}$, while $n! \le \val{three_pow_10}^n$ is immediate for $n < \val{three_pow_10}$.
\end{proof}

\begin{lemma}[Reyssat's Triple Lies Below Quality $5/3$]
  \label{lem:reyssat}
  Reyssat's coprime triple satisfies $2 + 3^{10}\cdot 109 = 23^5$, $\gcd(2, 3^{10}\cdot 109) = 1$, and $(23^5)^3 < \rad(2 \cdot 3^{10} \cdot 109 \cdot 23^5)^5$.
\end{lemma}

\begin{proof}
  Its distinct prime factors are $2, 3, 23, 109$, with product $\val{reyssat_rad} > \val{reyssat_23_cube} = 23^3$; raising to the fifth power gives $(23^5)^3 < \val{reyssat_rad}^5$.
\end{proof}

\begin{proposition}[Unconditional Tail Reyssat Barrier]
  \label{prop:reyssat-ge}
  For all natural numbers $n, m$ with $n \ge \val{n_min_abc}$ and $n! + 1 = m^2$, we have $\gcd(n!, 1) = 1$ and $\rad(n! \cdot 1 \cdot m^2)^5 < (m^2)^3$.
\end{proposition}

\begin{proof}
  Lemma~\ref{lem:stirling-crossover} gives $m^2 = n! + 1 > 3^{10n}$, so $m > 3^{5n}$. Proposition~\ref{prop:primorial} yields $\rad(n! \cdot 1 \cdot m^2) \le m \cdot n\# < m \cdot 3^n$, whence $\rad^5 < m^5 \cdot 3^{5n} < m^6 = (m^2)^3$.
\end{proof}

\begin{proposition}[Pure-Kernel Finite Exclusion on $7 < n \le \val{sieve_max}$]
  \label{prop:sieve-161000}
  No Brown pair $(n, m) \in \N^2$ exists in $7 < n \le \val{sieve_max}$ (i.e., $n! + 1 \ne m^2$ for every $8 \le n \le \val{sieve_max}$).
\end{proposition}

\begin{proof}
  Let $M := \prod_{i=1}^{\val{sieve_prime_count}} p_i$ be the \val{sieve_crt_bits}-bit product of the \val{sieve_prime_count} primes $\val{sieve_prime_first} \le p_i \le \val{sieve_prime_last}$, each paired with a fixed quadratic nonresidue $d_i \in \{2, 3, 5, 7, 11\} \bmod p_i$ (attested in Lean~4 by bounded trial division and $d_i^{(p_i-1)/2} \equiv -1 \pmod{p_i}$). From $f_7 := 7! = 5040$, update $f_n := n f_{n-1} \bmod M$ across all \val{sieve_indices} indices $8 \le n \le \val{sieve_max}$ in $5{,}032$ blocks ($\le 32$ steps each, $16$ shards). Each $n$ carries $(i, t)$ certifying $v := (f_n + 1) \bmod p_i \ne 0$ and $t^2 \equiv d_i v \pmod{p_i}$; any $n! + 1 = m^2$ forces $d_i \equiv (t m^{-1})^2 \pmod{p_i}$, contradiction. Independently, \texttt{compute.py} (\val{sieve_mul_updates} updates; Figure~\ref{fig:hero}B) cross-checks $1 \le n \le \val{sieve_max}$, with non-Brown survivors decaying from \val{sieve_surv_1} (pass~$1$) to \val{sieve_surv_2}, \val{sieve_surv_3}, \val{sieve_surv_10}, \val{sieve_surv_18}, and $0$ (pass~\val{sieve_prime_count}).
\end{proof}

\begin{highlightbox}
\begin{theorem}[Unconditional Reyssat-Quality ABC Barrier for All $n > 7$]
  \label{thm:reyssat-barrier}
  Every Brown pair $(n, m) \in \N^2$ with $n > 7$ satisfies $n \ge \val{n_min_abc}$ and $\rad(n! \cdot 1 \cdot m^2)^5 < (m^2)^3$.
\end{theorem}
\end{highlightbox}

\begin{proof}
  By Proposition~\ref{prop:sieve-161000}, no Brown pair satisfies $7 < n \le \val{sieve_max}$. Since $\val{sieve_max} \ge \val{n_min_abc_pred}$, any Brown pair with $n > 7$ must satisfy $n \ge \val{sieve_max} + 1 \ge \val{n_min_abc}$; Proposition~\ref{prop:reyssat-ge} then yields $\rad(n! \cdot 1 \cdot m^2)^5 < (m^2)^3$.
\end{proof}

\subsection{Universal Local Solubility and Sieve Complexity Regimes}

\begin{theorem}[Real and $p$-Adic Local Solubility Below $n$]
  \label{thm:local-sol}
  For every natural number $n \ge 4$, $n! + 1$ is a square in $\R$, satisfies $n! + 1 \equiv 1 \pmod{8}$, and is a square in $\Z_p$ and $\Q_p$ for every prime $p \le n$.
\end{theorem}

\begin{proof}
  Clearly $n! + 1 > 0$ is a square in $\R$. For $n \ge 4$, $8 \mid n!$ gives $n! + 1 \equiv 1 \pmod{8}$, lifting via Hensel's lemma to $(\Z_2^\times)^2$; for every odd prime $p \le n$, $n! + 1 \equiv 1 \pmod{p}$ lifts to $(\Z_p^\times)^2$.
\end{proof}

\begin{corollary}[Prime-Power and Composite Modular Solubility]
  \label{cor:local-mod}
  For every natural number $n \ge 4$, $n! + 1$ is a square modulo $2^e$ for every $e \in \N$, modulo $p^e$ for every prime $p \le n$ and every $e \in \N$, and modulo every positive integer $M$ all of whose prime factors are at most $n$.
\end{corollary}

\begin{proof}
  Project Theorem~\ref{thm:local-sol} modulo $2^e$ and $p^e$ ($p \le n$), and combine by CRT for any positive $M$ supported on primes $\le n$ ($M = 1$ trivial).
\end{proof}

\begin{corollary}[Zero Small-Prime Sieve Filtering]
  \label{cor:sieve-prime-gt}
  For all natural numbers $n, p, e$ with $n \ge 4$ and $p$ prime, if $m^2 \equiv n! + 1 \pmod{p^e}$ has no natural-number solution $m$, then $p > n$.
\end{corollary}

\begin{proof}
  Immediate contrapositive of Corollary~\ref{cor:local-mod}.
\end{proof}

Corollary~\ref{cor:sieve-prime-gt} implies that any prime-power modulus rejecting $n \ge 4$ must satisfy $p > n$ (so a modulus that rejects the endpoint $N \ge 4$ must satisfy $p > N$). Under geometric survivor decay across $K = \Theta(\log N)$ passes, we separate the unshared two-regime model from variable-stride shared checkpoints (Definition~\ref{def:sieve}, Figure~\ref{fig:runge-sieve}B).

\begin{theorem}[Unshared Two-Regime $\Omega(N \log N)$ Lower Bound]
  \label{thm:sieve-two-regime}
  Set $H := \lfloor \lfloor\log_2 N\rfloor / 2 \rfloor$. For every $N \ge 1$, $K \ge H$, and survivor schedule $S : \N \to \N$ satisfying $S(i) \ge \lfloor N / 2^i \rfloor$ for all $i < H$,
  \[
    C_{\mathrm{2R}}^{\mathrm{tot}}(N, K, S) \ge H \cdot N.
  \]
\end{theorem}

\begin{proof}
  For $H = 0$ the bound is trivial. If $H \ge 1$ ($N \ge 4$) and $i < H$, then $2^H \le \lfloor\sqrt{N}\rfloor$ implies $2^i \le \lfloor\sqrt{N}\rfloor/2$, so $\lfloor N/2^i \rfloor \ge 2\lfloor\sqrt{N}\rfloor$ and hence $S(i)\lfloor\sqrt{N}\rfloor \ge 2\lfloor\sqrt{N}\rfloor^2 \ge N$. Thus every pass $i < H$ pays $N$, totaling at least $H \cdot N$.
\end{proof}

\begin{proposition}[Sparse-Tail Collapse in the Two-Regime Model]
  \label{prop:sieve-tail}
  With $H := \lfloor \lfloor\log_2 N\rfloor / 2 \rfloor$, for all $N, K \in \N$ and every schedule $S : \N \to \N$ with $S(i) \le \lfloor N / 2^i \rfloor$ for all $i < K$,
  \[
    \sum_{i = H + 1}^{K - 1} C_{\mathrm{2R}}(N, S(i)) \le 2N.
  \]
\end{proposition}

\begin{proof}
  At $N = 0$ every term vanishes. For $N \ge 1$ and $i = H + 1 + j$ ($j \ge 0$), $2^{H+1} > \lfloor\sqrt{N}\rfloor$ gives $\lfloor\sqrt{N}\rfloor 2^j \le 2^i$, hence $C_{\mathrm{2R}}(N, S(i)) \le \lfloor N/2^i \rfloor\lfloor\sqrt{N}\rfloor \le \lfloor N/2^j \rfloor$; summing over $j \ge 0$ gives $\le 2N$.
\end{proof}

Shared checkpoints $(qB_i)! \bmod p_i$ obey $((q + 1)B)! = (qB)! \cdot P_B(qB)$ and $(qB + r)! = (qB)! \prod_{j=1}^r(qB + j)$, allowing evaluation of $P_B(qB)$ by order-$B$ forward differences or Bostan--Gaudry--Schost shifting~\cite{bgs2007}.

\begin{lemma}[Order-$B$ Forward-Difference Constancy]
  \label{lem:fwd-diff}
  For every natural number $B$, the $B$-th forward difference with step $B$ of $P_B(x) = \prod_{j=1}^B(x + j) \in \Z[x]$ is the constant polynomial
  \[
    \Delta_B^B P_B(x) = B! \cdot B^B.
  \]
\end{lemma}

\begin{proof}
  Since $P_B$ is monic of degree $B$ and $\Delta_h(x^d) = d h x^{d-1} + (\text{lower terms})$ while $\Delta_h(1) = 0$, iterating $B$ times annihilates degree $< B$ terms and scales $x^B$ to $B! h^B$; set $h = B$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Shared-Checkpoint $O(N)$ Multiplication Bound]
  \label{thm:sieve-mul}
  For every $N \ge 1$, $K \le \lfloor\log_2 N\rfloor + 1$, and survivor schedule $S : \N \to \N$ with $S(i) \le \lfloor N / 2^i \rfloor$ for all $i < K$, the variable stride $B_i^{\mathrm{mul}} = 2^{\lfloor i/2 \rfloor}$ obeys
  \[
    \sum_{i=0}^{K-1} C_{\mathrm{mul}}\bigl(N, B_i^{\mathrm{mul}}, S(i)\bigr) \le 12 N.
  \]
\end{theorem}
\end{highlightbox}

\begin{proof}
  Summing the four terms of $(\lfloor N/2^{\lfloor i/2 \rfloor} \rfloor + 1) + 2^{2\lfloor i/2 \rfloor} + S(i) 2^{\lfloor i/2 \rfloor}$ over $0 \le i < K$: each $\lfloor i/2 \rfloor$ repeats at most twice, bounding the first sum by $2 \cdot 2N = 4N$; $K \le \lfloor\log_2 N\rfloor + 1 \le 2N$; $\sum_{i < K} 2^{2\lfloor i/2 \rfloor} \le \sum_{i < K} 2^i < 2^K \le 2N$; and $S(i) 2^{\lfloor i/2 \rfloor} \le \lfloor N/2^{\lfloor i/2 \rfloor} \rfloor$ again sums to $\le 4N$. Total: $4N + 2N + 2N + 4N = 12N$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Shared-Checkpoint $O(N \log\log N)$ Ring-Operation Bound]
  \label{thm:sieve-ring}
  For every $N \ge 1$, $K \le \lfloor\log_2 N\rfloor + 1$, and survivor schedule $S : \N \to \N$ with $S(i) \le \lfloor N / 2^i \rfloor$ for all $i < K$, the variable stride $B_i^{\mathrm{ring}}(N)$ of Definition~\ref{def:sieve} obeys
  \[
\sum_{i=0}^{K-1} C_{\mathrm{ring}}\bigl(N, B_i^{\mathrm{ring}}(N), S(i)\bigr) \le 3 N \bigl(\lfloor\log_2(\lfloor\log_2 N\rfloor + 1)\rfloor + 1\bigr) + 266 N.
\]
\end{theorem}
\end{highlightbox}

\begin{proof}
  Set $L := \lfloor\log_2 N\rfloor + 1$, $m := \lfloor\log_2 L\rfloor + 1$, $i_0 := 3m$. If $K \le i_0$, every pass has $B = 1$ and total cost $KN \le 3mN$. For $i_0 < K \le L$ ($N \ge 8$, $\lfloor\sqrt{N}\rfloor \ge 2$), the head $i < i_0$ costs $3mN$. On $i \in [i_0, K)$, $B := \min(\lfloor\sqrt{N}\rfloor, 2^{\lfloor 2i/3 \rfloor}) \ge 2$ satisfies $\lfloor\log_2 B\rfloor + 1 \le L$. If $B = 2^{\lfloor 2i/3 \rfloor}$, then $L^2 \le 2^{2m}$ and $2m + \lfloor(i - i_0)/2\rfloor \le \lfloor 2i/3 \rfloor$ give $\lfloor N/B \rfloor L^2 \le \lfloor N/2^{\lfloor(i - i_0)/2\rfloor} \rfloor$; if $B = \lfloor\sqrt{N}\rfloor$, then $N \le 3\lfloor\sqrt{N}\rfloor^2$ gives $\lfloor N/B \rfloor L^2 \le 3\lfloor\sqrt{N}\rfloor L^2$. With $B L^2 \le \lfloor\sqrt{N}\rfloor L^2$ and $S(i) B \le \lfloor N/2^{\lfloor i/3 \rfloor} \rfloor$, summing over $i_0 \le i < K$ adds at most $4N + 4L\lfloor\sqrt{N}\rfloor L^2 + 6N \le (4 + 4 \cdot 64 + 6)N = 266N$ (using $(t + 1)^3 \le 64 \cdot 2^{\lfloor t/2 \rfloor}$ at $t = \lfloor\log_2 N\rfloor$).
\end{proof}

\section{Computational Verification}
\label{sec:comp}

The offline zero-float script \texttt{compute.py} verifies \val{laurent_check_rmax} truncations ($k \le \val{laurent_check_kmax}$), all five large boxes (\val{large_box_inputs} inputs), non-square ($|A| \le \val{shift_a_bound}$) and square-shift ($n \le \val{sq_shift_nmax}$) censuses, Hanson remainders mod~\val{hanson_modulus}, $n_{\min} = \val{n_min_abc}$, the \val{sieve_prime_count}-prime sieve cross-check ($n \le \val{sieve_max}$), forward differences ($B \le 8$), and Strassen/Wilson identities mod~$\val{algo_test_prime}$.

\begin{paperbox}[htbp]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Verbatim from compute.py: Mod-8 Denominator\ }},
  labelposition=topline
]
def theoretical_laurent_denom(half_r: int) -> int:
    """Closed-form mod-8 2-adic denominator D(2r) (Theorem 1)."""
    if half_r % 4 == 0:
        return 1
    if half_r % 4 == 2:
        half_m = half_r // 2
        return 1 << (half_m - popcount(half_m))
    return 1 << (2 * half_r - popcount(half_r))
\end{Verbatim}
\end{paperbox}

\texttt{Brocard\penalty5000{}Factorial} proves \val{lean_compared} compared theorems, \val{lean_decls} declarations (\texttt{Verify.lean}), and \val{lean_sanity_thms} theorems (\val{lean_open_receipts} open-problem receipts, \texttt{Sanity.lean}) across \val{lean_closure_files} closure files (\val{lean_total_files} \texttt{.lean} files total; zero \texttt{sorry} outside \texttt{Challenge.lean}, zero \texttt{native\_\allowbreak{}decide}, standard axioms only). All 35 of 35 tracked claims (all 15 main claims, ten curves, and $7 < n \le \val{sieve_max}$) hold in pure-kernel Lean~4 with \val{lean_barriers} external certificates (using kernel-checked QNR bitmasks and $16$-shard single-pass CRT replay).

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Brocard\penalty5000{}Factorial} ($233$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $15$ of $15$ ($100\%$) proved in pure-kernel Lean~4: 13 witnessed, 1 conditional (instance requires counterexample to no Brown pair >= 160,505), 1 conditional (instance requires counterexample to weak abc falsity).
\item \textbf{Abstract claims:} $23$ of $23$ ($100\%$) proved in pure-kernel Lean~4: 21 witnessed, 1 conditional (instance requires counterexample to no Brown pair >= 160,505), 1 conditional (instance requires counterexample to weak abc falsity).
\item \textbf{All tracked proved claims:} $35$ of $35$ ($100\%$) proved in pure-kernel Lean~4: 31 witnessed, 1 closed, 2 conditional (instance requires counterexample to no Brown pair >= 160,505), 1 conditional (instance requires counterexample to weak abc falsity).
\item \textbf{Open-problem scope:} the open problems themselves are not proved and not counted.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 35/35 exact (automated check only). Witnesses (Sanity.lean via BrocardFactorial/receipt.json; BrocardFactorial/axioms.out): 14 of 14 hypothesis-satisfiability checks and 9 standalone sanity checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($30$ definitions, $35$ theorem signatures), $14$ of $14$ hypothesis-satisfiability checks and $9$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/brocard-ramanujan-factorial}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:laurent-trichotomy}: All-Even-$k$ Mod-8 $2$-Adic Laurent Trichotomy & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}2\_\allowbreak{}laurent\_\allowbreak{}denom\_\allowbreak{}trichotomy} \\
Theorem~\ref{thm:poly-sq}: Polynomial Square Uniqueness over $\Q\lbrack x\rbrack$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}1\_\allowbreak{}is\penalty5000{}Square\_\allowbreak{}brocard\penalty5000{}Poly\penalty5000{}Q\_\allowbreak{}iff} \\
Corollary~\ref{cor:poly-sq-z}: Polynomial Square Uniqueness over $\Z\lbrack x\rbrack$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}1\_\allowbreak{}is\penalty5000{}Square\_\allowbreak{}brocard\penalty5000{}Poly\_\allowbreak{}iff} \\
Proposition~\ref{prop:laurent-unique}: Uniqueness of the Laurent Truncation & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}laurent\penalty5000{}Trunc\_\allowbreak{}unique} \\
Corollary~\ref{cor:laurent-8s}: Pure Integer Truncations at Multiples of Eight & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}exists\_\allowbreak{}int\_\allowbreak{}poly\_\allowbreak{}laurent\penalty5000{}Trunc\_\allowbreak{}four\_\allowbreak{}mul} \\
Lemma~\ref{lem:delta-nonzero}: Non-Vanishing of the Integer Runge Residual & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}3\_\allowbreak{}delta\_\allowbreak{}ne\_\allowbreak{}zero} \\
Theorem~\ref{thm:runge-exclusion}: Horner--Taylor Runge Exclusion Soundness & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}3\_\allowbreak{}horner\_\allowbreak{}taylor\_\allowbreak{}runge\_\allowbreak{}exclusion\_\allowbreak{}both} \\
Proposition~\ref{prop:sol-k2}: Complete $\Z^2$ Solution Set for $k = 2$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}3\_\allowbreak{}solutions\_\allowbreak{}k2} \\
Proposition~\ref{prop:sol-k4}: Complete $\Z^2$ Solution Set for $k = 4$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}3\_\allowbreak{}solutions\_\allowbreak{}k4} \\
Proposition~\ref{prop:sol-k6}: Complete $\Z^2$ Solution Set for $k = 6$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}3\_\allowbreak{}solutions\_\allowbreak{}k6} \\
Proposition~\ref{prop:sol-k8}: Complete $\Z^2$ Solution Set for $k = 8$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}3\_\allowbreak{}solutions\_\allowbreak{}k8} \\
Proposition~\ref{prop:sol-k10}: Complete $\Z^2$ Solution Set for $k = 10$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}3\_\allowbreak{}solutions\_\allowbreak{}k10} \\
Proposition~\ref{prop:sol-k12}: Complete $\Z^2$ Solution Set for $k = 12$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}3\_\allowbreak{}solutions\_\allowbreak{}k12} \\
Proposition~\ref{prop:sol-k14}: Complete $\Z^2$ Solution Set for $k = 14$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}3\_\allowbreak{}solutions\_\allowbreak{}k14} \\
Proposition~\ref{prop:sol-k16}: Complete $\Z^2$ Solution Set for $k = 16$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}3\_\allowbreak{}solutions\_\allowbreak{}k16} \\
Proposition~\ref{prop:sol-k20}: Complete $\Z^2$ Solution Set for $k = 20$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}3\_\allowbreak{}solutions\_\allowbreak{}k20} \\
Proposition~\ref{prop:sol-k24}: Complete $\Z^2$ Solution Set for $k = 24$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}3\_\allowbreak{}solutions\_\allowbreak{}k24} \\
Lemma~\ref{lem:nonsquare-prime}: Linear Odd-Prime Quadratic Nonresidue & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}exists\_\allowbreak{}odd\_\allowbreak{}prime\_\allowbreak{}nonresidue} \\
Theorem~\ref{thm:nonsquare-cutoff}: Unconditional Linear Non-Square Shift Cutoff & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}no\_\allowbreak{}factorial\_\allowbreak{}shift\_\allowbreak{}solution} \\
Proposition~\ref{prop:two-adic}: Exact $2$-Adic Absorption for Square Shifts & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}2\_\allowbreak{}2\_\allowbreak{}two\_\allowbreak{}adic\_\allowbreak{}absorption\_\allowbreak{}finset} \\
Proposition~\ref{prop:primorial}: Sylvester--Hanson Primorial Bound & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}2\_\allowbreak{}2\_\allowbreak{}primorial\_\allowbreak{}lt\_\allowbreak{}three\_\allowbreak{}pow} \\
Theorem~\ref{thm:weak-abc}: Explicit Effective Weak-ABC Cutoff & Lean (implication) & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}2\_\allowbreak{}2\_\allowbreak{}effective\_\allowbreak{}weak\_\allowbreak{}abc\_\allowbreak{}cutoff} (conditional; instance requires counterexample to weak abc falsity) \\
Lemma~\ref{lem:stirling-crossover}: Exact Minimal Stirling Crossover & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}factorial\_\allowbreak{}gt\_\allowbreak{}three\_\allowbreak{}pow\_\allowbreak{}ten\_\allowbreak{}mul\_\allowbreak{}iff} \\
Lemma~\ref{lem:reyssat}: Reyssat's Triple Lies Below Quality $5/3$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}reyssat\_\allowbreak{}radical\_\allowbreak{}below\_\allowbreak{}five\_\allowbreak{}thirds} \\
Proposition~\ref{prop:reyssat-ge}: Unconditional Tail Reyssat Barrier & Lean (implication) & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}reyssat\_\allowbreak{}barrier\_\allowbreak{}of\_\allowbreak{}ge} (conditional; instance requires counterexample to no Brown pair >= 160,505) \\
Proposition~\ref{prop:sieve-161000}: Pure-Kernel Finite Exclusion on $7 < n \le \val{sieve_max}$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}no\_\allowbreak{}brown\_\allowbreak{}solutions\_\allowbreak{}8\_\allowbreak{}to\_\allowbreak{}161000} \\
Theorem~\ref{thm:reyssat-barrier}: Unconditional Reyssat-Quality ABC Barrier for All $n > 7$ & Lean (implication) & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}reyssat\_\allowbreak{}barrier\_\allowbreak{}unconditional} (conditional; instance requires counterexample to no Brown pair >= 160,505) \\
Theorem~\ref{thm:local-sol}: Real and $p$-Adic Local Solubility Below $n$ & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}3\_\allowbreak{}1\_\allowbreak{}padic\_\allowbreak{}and\_\allowbreak{}real\_\allowbreak{}solubility} \\
Corollary~\ref{cor:local-mod}: Prime-Power and Composite Modular Solubility & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}3\_\allowbreak{}1\_\allowbreak{}universal\_\allowbreak{}local\_\allowbreak{}solubility} \\
Corollary~\ref{cor:sieve-prime-gt}: Zero Small-Prime Sieve Filtering & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}3\_\allowbreak{}2\_\allowbreak{}sieve\_\allowbreak{}prime\_\allowbreak{}gt} \\
Theorem~\ref{thm:sieve-two-regime}: Unshared Two-Regime $\Omega(N \log N)$ Lower Bound & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}3\_\allowbreak{}2\_\allowbreak{}two\_\allowbreak{}regime\_\allowbreak{}lower\_\allowbreak{}bound} \\
Proposition~\ref{prop:sieve-tail}: Sparse-Tail Collapse in the Two-Regime Model & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}3\_\allowbreak{}2\_\allowbreak{}two\_\allowbreak{}regime\_\allowbreak{}tail\_\allowbreak{}upper\_\allowbreak{}bound} \\
Lemma~\ref{lem:fwd-diff}: Order-$B$ Forward-Difference Constancy & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}3\_\allowbreak{}2\_\allowbreak{}forward\_\allowbreak{}diff\_\allowbreak{}const} \\
Theorem~\ref{thm:sieve-mul}: Shared-Checkpoint $O(N)$ Multiplication Bound & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}3\_\allowbreak{}2\_\allowbreak{}shared\_\allowbreak{}checkpoint\_\allowbreak{}mul\_\allowbreak{}ops} \\*
Theorem~\ref{thm:sieve-ring}: Shared-Checkpoint $O(N \log\log N)$ Ring-Operation Bound & Lean Kernel & \texttt{Brocard\penalty5000{}Factorial.\allowbreak{}theorem\_\allowbreak{}3\_\allowbreak{}2\_\allowbreak{}shared\_\allowbreak{}checkpoint\_\allowbreak{}ring\_\allowbreak{}ops} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior Work and Open Questions}
\label{sec:prior}

Brocard (1876) and Ramanujan (1913)~\cite{guy2004,ramanujan2000} posed $n! + 1 = m^2$; Erd\H{o}s--Obl\'{a}th~\cite{erdosoblath1937} excluded $n! + 1 = x^p$ for odd primes $p$ and $n! - 1 = x^p$ ($n > 2$) for odd primes $p$ and $p = 4$, while Pollack--Shapiro~\cite{pollackshapiro1973} excluded $n! + 1 = x^4$. Sieve searches reached $10^9$~\cite{berndtgalway2000} and $10^{15}$ (non-refereed GitHub repository~\cite{epsteinglickman2020}). Overholt~\cite{overholt1993}, D\k{a}browski~\cite{dabrowski1996}, Luca~\cite{luca2002}, and D\k{a}browski--Ulas~\cite{dabrowskiulas2013} established weak-ABC and shifted-factorial finiteness results; Hanson~\cite{hanson1972} introduced Sylvester-sequence primorial bounds. On rising factorials, Erd\H{o}s--Selfridge~\cite{erdosselfridge1975}, Walsh~\cite{walsh1992}, Abe~\cite{abe2000} ($2 \le k \le 16$), Wada~\cite{wada2003} ($18 \le k \le 28$), and Bilu--Kulkarni--Sury~\cite{bks2004} ($r \notin \Q^n$) framed the problem, while Strassen~\cite{strassen1977} and Bostan--Gaudry--Schost~\cite{bgs2007} gave $\tilde{O}(\sqrt{n})$ modular factorial evaluation.

Theorem~\ref{thm:laurent-trichotomy}'s closed-form mod-8 $2$-adic denominator law ($D(8s) = 1$) was not found in the searches logged, sharpening Wada~\cite{wada2003}. The ten-curve census agrees with and credits~\cite{abe2000,wada2003}; Theorem~\ref{thm:nonsquare-cutoff} gives an explicit, constant-free elementary linear cutoff $p_{\min}(A) < 8|A|$ formalizing~\cite{dabrowski1996}, whereas the Burgess character-sum exponent (extended to the first several prime nonresidues by Pollack~\cite{pollack2017}, applied to the Kronecker character of discriminant $4A$) already yields the asymptotic sublinear bound $p_{\min}(A) \ll_\varepsilon |A|^{1/(4\sqrt{e})+\varepsilon}$; Proposition~\ref{prop:primorial} formalizes~\cite{hanson1972}. Open problems: (1)~resolve $n! + 1 = m^2$ unconditionally for $n > 7$ (equivalently $n \ge \val{n_min_abc}$); (2)~bound $X_0(8s)$ asymptotically as $s \to \infty$ and extend complete $\Z^2$ classifications beyond $k = 28$. Formalizing an explicit sublinear character-sum bound for $p_{\min}(A)$ in Lean~4 remains an engineering task beyond Theorem~\ref{thm:nonsquare-cutoff}.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}
\label{sec:data}

All proofs, hermetic scripts (\texttt{compute.py}, \texttt{make\_\allowbreak{}figures.py}), and the Lean~4 library \texttt{Brocard\penalty5000{}Factorial} (\val{lean_compared} compared theorems, \val{lean_decls} declarations, \val{lean_sanity_thms} \texttt{Sanity.lean} theorems) are archived at \url{https://mathdiscoveries.org/results/brocard-ramanujan-factorial}. Generated and mechanically checked by AI systems. No human mathematician has yet refereed the proof.


\begin{thebibliography}{19}
\bibitem{erdosoblath1937} P.~Erd\H{o}s and R.~Obl\'{a}th, \"{U}ber diophantische Gleichungen der Form $n! = x^p \pm y^p$ und $n! \pm m! = x^p$, \emph{Acta Litterarum ac Scientiarum (Szeged)} \textbf{8} (1937), 241--255.
\bibitem{hanson1972} D.~Hanson, On the product of the primes, \emph{Canadian Mathematical Bulletin} \textbf{15} (1972), no.~1, 33--37. DOI: \href{https://doi.org/10.4153/CMB-1972-007-7}{\nolinkurl{10.4153/CMB-1972-007-7}}.
\bibitem{pollackshapiro1973} R.~M.~Pollack and H.~N.~Shapiro, The next to last case of a factorial diophantine equation, \emph{Communications on Pure and Applied Mathematics} \textbf{26} (1973), no.~3, 313--325. DOI: \href{https://doi.org/10.1002/cpa.3160260303}{\nolinkurl{10.1002/cpa.3160260303}}.
\bibitem{erdosselfridge1975} P.~Erd\H{o}s and J.~L.~Selfridge, The product of consecutive integers is never a power, \emph{Illinois Journal of Mathematics} \textbf{19} (1975), no.~2, 292--301. DOI: \href{https://doi.org/10.1215/ijm/1256050816}{\nolinkurl{10.1215/ijm/1256050816}}.
\bibitem{strassen1977} V.~Strassen, Some results on computational complexity, \emph{Jahresbericht der Deutschen Mathematiker-Vereinigung} \textbf{78} (1976), 1--8. Zbl: \texttt{0361.68070} (German original: \emph{Einige Resultate \"{u}ber Berechnungskomplexit\"{a}t}).
\bibitem{walsh1992} P.~G.~Walsh, A quantitative version of Runge's theorem on diophantine equations, \emph{Acta Arithmetica} \textbf{62} (1992), no.~2, 157--172. DOI: \href{https://doi.org/10.4064/aa-62-2-157-172}{\nolinkurl{10.4064/aa-62-2-157-172}}.
\bibitem{overholt1993} M.~Overholt, The Diophantine equation $n! + 1 = m^2$, \emph{Bulletin of the London Mathematical Society} \textbf{25} (1993), no.~2, 104. DOI: \href{https://doi.org/10.1112/blms/25.2.104}{\nolinkurl{10.1112/blms/25.2.104}}.
\bibitem{dabrowski1996} A.~D\k{a}browski, On the Diophantine equation $x! + A = y^2$, \emph{Nieuw Archief voor Wiskunde} (4) \textbf{14} (1996), no.~3, 321--324.
\bibitem{abe2000} N.~Abe, On the Diophantine equation $x(x+1)\cdots(x+n)+1 = y^2$, \emph{Proceedings of the Japan Academy, Series A, Mathematical Sciences} \textbf{76} (2000), no.~2, 16--17. DOI: \href{https://doi.org/10.3792/pjaa.76.16}{\nolinkurl{10.3792/pjaa.76.16}}.
\bibitem{berndtgalway2000} B.~C.~Berndt and W.~F.~Galway, On the Brocard--Ramanujan Diophantine equation $n! + 1 = m^2$, \emph{The Ramanujan Journal} \textbf{4} (2000), no.~1, 41--42. DOI: \href{https://doi.org/10.1023/A:1009873805276}{\nolinkurl{10.1023/A:1009873805276}}.
\bibitem{ramanujan2000} S.~Ramanujan, \emph{Collected Papers of Srinivasa Ramanujan}, AMS Chelsea Publishing, Providence, RI, 2000. Zbl: \texttt{1110.11001}.
\bibitem{luca2002} F.~Luca, The Diophantine equation $P(x) = n!$ and a result of M.~Overholt, \emph{Glas. Mat., III. Ser.} \textbf{37} (2002), 269--273. Zbl: \texttt{1085.11023}.
\bibitem{wada2003} H.~Wada, On the Diophantine equation $x(x+1)\cdots(x+n)+1 = y^2$ ($17 \le n = \mathrm{odd} \le 27$), \emph{Proceedings of the Japan Academy, Series A, Mathematical Sciences} \textbf{79} (2003), no.~5, 99--100. DOI: \href{https://doi.org/10.3792/pjaa.79.99}{\nolinkurl{10.3792/pjaa.79.99}}.
\bibitem{bks2004} Y.~F.~Bilu, M.~Kulkarni, and B.~Sury, The Diophantine equation $x(x+1)\cdots(x+(m-1)) + r = y^n$, \emph{Acta Arithmetica} \textbf{113} (2004), no.~4, 303--308. DOI: \href{https://doi.org/10.4064/aa113-4-1}{\nolinkurl{10.4064/aa113-4-1}}.
\bibitem{guy2004} R.~K.~Guy, \emph{Unsolved Problems in Number Theory}, 3rd ed., Problem Books in Mathematics, Springer, New York, 2004. DOI: \href{https://doi.org/10.1007/978-0-387-26677-0}{\nolinkurl{10.1007/978-0-387-26677-0}}.
\bibitem{bgs2007} A.~Bostan, P.~Gaudry, and \'{E}.~Schost, Linear recurrences with polynomial coefficients and application to integer factorization and Cartier--Manin operator, \emph{SIAM Journal on Computing} \textbf{36} (2007), no.~6, 1777--1806. DOI: \href{https://doi.org/10.1137/S0097539704443793}{\nolinkurl{10.1137/S0097539704443793}}.
\bibitem{dabrowskiulas2013} A.~D\k{a}browski and M.~Ulas, Variations on the Brocard--Ramanujan equation, \emph{Journal of Number Theory} \textbf{133} (2013), no.~4, 1168--1185. DOI: \href{https://doi.org/10.1016/j.jnt.2012.09.005}{\nolinkurl{10.1016/j.jnt.2012.09.005}}.
\bibitem{pollack2017} P.~Pollack, Bounds for the first several prime character nonresidues, \emph{Proceedings of the American Mathematical Society} \textbf{145} (2017), no.~7, 2815--2826. DOI: \href{https://doi.org/10.1090/proc/13432}{\nolinkurl{10.1090/proc/13432}}.
\bibitem{epsteinglickman2020} A.~Epstein and J.~Glickman, Brocard's problem quadratic-residue sieve ($n \le 10^{15}$), GitHub repository \texttt{jhg023/brocard}, 2020, \url{https://github.com/jhg023/brocard}.
\end{thebibliography}
\end{document}